\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=15.35cm,textheight=23.4cm,centering,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype,indentfirst}
\usepackage{tikz}
\usepackage{hyperref}
\definecolor{linkblue}{RGB}{24,62,110}
\definecolor{citegreen}{RGB}{10,97,73}
\definecolor{edgeblue}{RGB}{33,79,118}
\definecolor{edgeaccent}{RGB}{161,58,32}
\hypersetup{
  colorlinks=true,linkcolor=linkblue,citecolor=citegreen,urlcolor=linkblue,
  pdftitle={Biclique covers of graphs with given chromatic number},
  pdfauthor={Ting Huang, Jiabao Yang, and Yaojun Chen},
  pdfkeywords={biclique cover, chromatic number, complete graph, subcube partition}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\newtheorem{conjecture}{Conjecture}
\theoremstyle{definition}
\newtheorem{claim}{Claim}

\title{Biclique covers of graphs with given chromatic number}
\author{Ting HUANG, Jiabao YANG, and Yaojun CHEN\thanks{Corresponding author. Email: \href{mailto:yaojunc@nju.edu.cn}{yaojunc@nju.edu.cn}}\\[2pt]
{\small School of Mathematics, Nanjing University, Nanjing 210093, P.R. CHINA}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
A biclique cover of a graph $G$ is a collection of complete bipartite subgraphs of $G$ whose union contains every edge of $G$.
We use $b(G)$ to denote the minimum sum of the orders of the bicliques in such a cover.
For a graph $G$ of chromatic number $k$, Mubayi and Vishwanathan (2009) conjectured that $b(G)\ge k\log_2 k$ and proved that $b(G)\ge (1-o(1))k\log_2 k$ as $k\to\infty$.
We confirm their conjecture by showing that, for $k\ge 2$ and $h=\lceil\log_2 k\rceil$,
\[
    b(G)\ge b(K_k)=(h+1)k-2^h.
\]
Equality holds if and only if the nonisolated vertices of $G$ induce a copy of $K_k$.
We also determine the possible numbers of bicliques in a cover of $K_k$ attaining $b(K_k)$.
They are precisely the integers from $h$ to $k-1$, and such a cover has $k-1$ bicliques if and only if every edge is covered exactly once.

\medskip
\noindent\textbf{Keywords:} biclique cover, chromatic number, complete graph, subcube partition

\smallskip
\noindent\textbf{2020 Mathematics Subject Classification:} 05C70, 05C15
\end{abstract}

\section{Introduction}

Throughout this paper, all graphs are finite and simple, and all logarithms are to base~$2$.
We denote by $K_n$ the complete graph on $n$ vertices and by $\chi(G)$ the chromatic number of a graph $G$.
A \emph{biclique} is a complete bipartite graph with both parts nonempty.
We write $B=(X,Y)$ for a biclique with parts $X$ and $Y$, and denote its order by $|B|=|X|+|Y|$.

A collection of bicliques $B_1,B_2,\ldots,B_m$ is called a \emph{biclique cover} of $G$ if each $B_i$ is a subgraph of $G$ and every edge of $G$ belongs to at least one $B_i$.
The bicliques need not be induced subgraphs, and repetitions are allowed.
If each edge is covered exactly once, the edge sets of the bicliques form a partition of $E(G)$.

For partitions of the edge set of a complete graph, Graham and Pollak established the following classical result.

\begin{theorem}[Graham and Pollak~\cite{GrahamPollak1971}]\label{thm:gp}
If the edge sets of $m$ bicliques form a partition of $E(K_n)$, then $m\ge n-1$.
\end{theorem}

Alon, Saks, and Seymour conjectured that the same lower bound holds if $K_n$ is replaced by any graph of chromatic number $n$.
This conjecture was disproved by Huang and Sudakov~\cite{HuangSudakov2012}.

For a given cover, we may count how many bicliques contain each vertex.
Fishburn and Hammer~\cite{FishburnHammer1996} and Pinto~\cite{Pinto2014} studied the minimum possible value of the largest of these counts.

In this paper, we consider the sum of these counts, which is precisely the sum of the orders of the bicliques.
We denote by $b(G)$ the minimum of $\sum_{i=1}^m |B_i|$ over all biclique covers of $G$.
For an edgeless graph, the empty cover gives $b(G)=0$.

The problem for complete graphs can be stated in terms of separating systems, the study of which goes back to R\'enyi~\cite{Renyi1961} and Katona~\cite{Katona1966}.
A collection of pairs $(X_i,Y_i)$ of disjoint nonempty subsets of an $n$-element set is a \emph{weakly separating system} if any two distinct elements lie in opposite parts of some pair.
Identifying the elements with the vertices of $K_n$, we see that such a system gives a biclique cover of $K_n$, and conversely.
Hansel~\cite{Hansel1964} and Katona and Szemer\'edi~\cite{KatonaSzemeredi1967} proved that $b(K_n)\ge n\log n$.
The least number of bicliques needed to cover $K_n$ is well known to be $\lceil\log n\rceil$.
Bollob\'as and Scott determined the minimum sum of their orders and gave a cover attaining both minima.

\begin{theorem}[Bollob\'as and Scott~\cite{BollobasScott2007}]\label{thm:complete}
Let $n\ge 2$ and $h=\lceil\log n\rceil$.
Every biclique cover of $K_n$ has at least $h$ members, and $b(K_n)=(h+1)n-2^h$.
There is a cover of $K_n$ by $h$ bicliques whose orders sum to $b(K_n)$.
\end{theorem}

Bollob\'as and Scott expressed the minimum sum as $an+2\ell$, where $n=2^a+\ell$ for integers $a$ and $\ell$ with $0\le\ell<2^a$.
If $\ell=0$, then $h=a$ and both expressions equal $an$.
If $\ell>0$, then $h=a+1$ and $an+2\ell=(a+2)n-2^{a+1}$.

Let $G$ be a graph with chromatic number $k\ge 2$.
If $G$ contains a copy of $K_k$, restricting a biclique cover of $G$ to this clique gives $b(G)\ge b(K_k)\ge k\log k$.
Motivated by the conjecture of Alon, Saks, and Seymour, Mubayi and Vishwanathan proposed the following bound for all graphs of chromatic number $k$.

\begin{conjecture}[Mubayi and Vishwanathan~\cite{MubayiVishwanathan2009}]\label{conj:mv}
If $\chi(G)=k\ge 1$, then $b(G)\ge k\log k$.
\end{conjecture}
In the same paper, Mubayi and Vishwanathan proved that, for sufficiently large $k$,
\[
    b(G)\ge k\log k-k\log\log k-k\log\log\log k.
\]
Their proof uses a simple observation about a proper $k$-coloring of $G$.
The vertices in color classes of size one form a clique, since otherwise two such classes could be combined into one.
We use this observation in Subsection~\ref{subsec:weights} to choose weights for the vertices of $G$.

Several related bounds for $b(G)$ are known.
Let $n$ be the order of $G$, and let $d_G(v)$ and $\alpha(G)$ denote the degree of $v$ and the independence number of $G$, respectively.
Katona and Szemer\'edi~\cite{KatonaSzemeredi1967} proved the first inequality below, and the second follows from the counting argument of Hansel~\cite{Hansel1964} (see also~\cite{MubayiVishwanathan2009}).
\[
    b(G)\ge \sum_{v\in V(G)}\log\frac{n}{n-d_G(v)}
    \qquad\text{and}\qquad
    b(G)\ge n\log\frac{n}{\alpha(G)}.
\]
For each vertex $v$, let $\alpha_v$ be the maximum size of an independent set containing $v$.
Alon~\cite{Alon2026} showed that $b(G)\ge\sum_{v\in V(G)}\log(n/\alpha_v)$.
This implies both bounds, since an independent set containing $v$ avoids all its neighbors, and hence $\alpha_v\le\min\{\alpha(G),n-d_G(v)\}$.
For results on covers in which each edge of a complete graph is covered at least a prescribed number of times, we refer the reader to Kim and Lee~\cite{KimLee2026} and Alon~\cite{Alon2026}.

The bound in terms of $\alpha(G)$ alone may be much smaller than the one in Conjecture~\ref{conj:mv}.
For example, let $k\ge 4$, and join every vertex of $K_{k-3}$ to every vertex of a disjoint cycle of length $2k+1$.
The cycle requires three colors, none of which can be used on the clique.
Thus the resulting graph $G$ has chromatic number $k$.
A clique in $G$ contains at most two vertices of the cycle, so $G$ contains no $K_k$.
Any independent set of $G$ lies entirely in the clique or entirely in the cycle.
On the cycle, we may take $k$ alternate vertices, and we cannot take more since each chosen vertex must be followed by an unchosen one.
Hence $n=3k-2$, $\alpha(G)=k$, and $n\log(n/\alpha(G))<3k\log 3$.

Does $b(G)\ge b(K_k)$ still hold if $G$ contains no $K_k$?
Our first result shows that the inequality is then strict.

\begin{theorem}\label{thm:chromatic}
Let $G$ be a graph with chromatic number $k\ge 2$, and let $h=\lceil\log k\rceil$.
Then
\[
    b(G)\ge b(K_k)=(h+1)k-2^h.
\]
Moreover, equality holds if and only if the nonisolated vertices of $G$ induce a copy of $K_k$.
\end{theorem}

The line $y=(h+1)x-2^h$ joins the points of the curve $y=x\log x$ at $x=2^{h-1}$ and $x=2^h$.
By strict convexity, the curve lies strictly below this line between the two points.
Since $2^{h-1}<k\le 2^h$, we have $b(K_k)\ge k\log k$, with equality if and only if $k$ is a power of two.
Thus Theorem~\ref{thm:chromatic} confirms Conjecture~\ref{conj:mv} for $k\ge 2$, and the case $k=1$ is immediate.

We next consider the number of bicliques in a cover of $K_k$ attaining $b(K_k)$.
Theorem~\ref{thm:complete} shows that $h$ bicliques suffice.
What other numbers are possible?

For example, $b(K_6)=16$ by Theorem~\ref{thm:complete}.
The three bicliques in Figure~\ref{fig:cover} have orders $6$, $6$, and $4$, respectively.
The biclique $B_1$ covers all edges between $\{a,b\}$ and $\{c,d,e,f\}$.
Among the edges left uncovered by $B_1$, $B_2$ covers $ab$ and all edges between $\{c,d\}$ and $\{e,f\}$.
The two remaining edges $cd$ and $ef$ are covered by $B_3$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
    x=1cm,y=1cm,vertex/.style={circle,fill=edgeblue,inner sep=1.65pt},
    edge/.style={draw=edgeblue!82,line width=.55pt},
    shared/.style={draw=edgeaccent,line width=1.25pt},
    every label/.style={font=\small,inner sep=2.4pt}]
  \foreach \v/\angle in {a/120,b/60,c/0,d/-60,e/-120,f/180}
    \coordinate (K\v) at (\angle:1.09);
  \foreach \u/\v in {a/b,a/c,a/d,a/e,a/f,b/c,b/d,b/e,b/f,c/d,c/e,c/f,d/e,d/f,e/f}
    \draw[edge] (K\u)--(K\v);
  \draw[shared] (Ka)--(Ke);
  \foreach \v/\angle in {a/120,b/60,c/0,d/-60,e/-120,f/180}
    \node[vertex,label=\angle:$\v$] at (K\v) {};
  \node at (0,-1.66) {$K_6$};
  \node at (1.97,0) {$=$};
  \begin{scope}[xshift=3.97cm]
    \foreach \v/\y in {a/.52,b/-.52} \coordinate (L\v) at (-.97,\y);
    \foreach \v/\y in {c/1.02,d/.34,e/-.34,f/-1.02} \coordinate (R\v) at (.97,\y);
    \foreach \u in {a,b} \foreach \v in {c,d,e,f} \draw[edge] (L\u)--(R\v);
    \draw[shared] (La)--(Re);
    \foreach \v in {a,b} \node[vertex,label=left:$\v$] at (L\v) {};
    \foreach \v in {c,d,e,f} \node[vertex,label=right:$\v$] at (R\v) {};
    \node at (0,-1.66) {$B_1$};
  \end{scope}
  \node at (5.83,0) {$\cup$};
  \begin{scope}[xshift=7.69cm]
    \foreach \v/\y in {a/.9,c/0,d/-.9} \coordinate (L\v) at (-.97,\y);
    \foreach \v/\y in {b/.9,e/0,f/-.9} \coordinate (R\v) at (.97,\y);
    \foreach \u in {a,c,d} \foreach \v in {b,e,f} \draw[edge] (L\u)--(R\v);
    \draw[shared] (La)--(Re);
    \foreach \v in {a,c,d} \node[vertex,label=left:$\v$] at (L\v) {};
    \foreach \v in {b,e,f} \node[vertex,label=right:$\v$] at (R\v) {};
    \node at (0,-1.66) {$B_2$};
  \end{scope}
  \node at (9.55,0) {$\cup$};
  \begin{scope}[xshift=11.41cm]
    \foreach \v/\y in {c/.65,e/-.65} \coordinate (L\v) at (-.97,\y);
    \foreach \v/\y in {d/.65,f/-.65} \coordinate (R\v) at (.97,\y);
    \foreach \u in {c,e} \foreach \v in {d,f} \draw[edge] (L\u)--(R\v);
    \foreach \v in {c,e} \node[vertex,label=left:$\v$] at (L\v) {};
    \foreach \v in {d,f} \node[vertex,label=right:$\v$] at (R\v) {};
    \node at (0,-1.66) {$B_3$};
  \end{scope}
\end{tikzpicture}
\caption{A cover of $K_6$ of total order $16$. Both $B_1$ and $B_2$ cover the edge $ae$.}
\label{fig:cover}
\end{figure}

We may replace $B_2$ by $(\{a\},\{b\})$ and $(\{c,d\},\{e,f\})$, since $B_1$ covers every edge of $B_2$ omitted in this replacement.
The second of the new bicliques covers $cf$ and $de$, so we may also replace $B_3$ by the two single edges $cd$ and $ef$.
Each replacement preserves the sum of the orders.
We thus obtain covers with three, four, and five bicliques, respectively.
In the last cover, each edge is covered exactly once.

\begin{theorem}\label{thm:number}
Let $k\ge 2$ and $m\ge 1$ be integers, and let $h=\lceil\log k\rceil$.
There is a cover of $K_k$ by $m$ bicliques whose orders sum to $b(K_k)$ if and only if $h\le m\le k-1$.
Moreover, in any cover attaining $b(K_k)$, the number of bicliques is $k-1$ if and only if each edge is covered exactly once.
\end{theorem}

\section{Preliminaries}\label{sec:prelim}

Let $B_1,B_2,\ldots,B_m$ be a biclique cover of a graph $G$, where $B_i=(X_i,Y_i)$ for $1\le i\le m$.
For each vertex $v$ of $G$, we denote by $r(v)$ the number of bicliques in the cover containing $v$.
Counting the pairs $(v,i)$ with $v\in V(B_i)$ in two ways gives
\begin{equation}\label{eq:count}
    \sum_{i=1}^m |B_i|=\sum_{v\in V(G)}r(v).
\end{equation}

For $U\subseteq V(G)$, let $G-U$ denote the subgraph of $G$ induced by $V(G)\setminus U$, and write $G-v$ for $G-\{v\}$.
To restrict the cover to $G-U$, delete $U$ from both parts of each biclique and discard any biclique left with an empty part.
Every edge of $G-U$ still has its ends in opposite parts of some remaining biclique.
By~\eqref{eq:count}, removing the vertices of $U$ reduces the total order by $\sum_{v\in U}r(v)$.
Discarding a biclique reduces it further by the number of vertices left in its other part.

We next describe a counting argument of Hansel~\cite{Hansel1964} in a form that will be useful for Theorems~\ref{thm:chromatic} and~\ref{thm:number}.
For each $i$, choose one of $X_i$ and $Y_i$, and delete the union of the chosen sets from $V(G)$.
The remaining vertices form an independent set, since at least one end of every edge is deleted.

We represent the choices by the points $x=(x_1,x_2,\ldots,x_m)$ of $\{0,1\}^m$.
If $x_i=0$, we delete $Y_i$, and if $x_i=1$, we delete $X_i$.
For $v\in V(G)$, let $Q_v$ consist of the points for which $v$ survives.
Thus $Q_v$ is obtained by fixing $x_i=0$ whenever $v\in X_i$ and $x_i=1$ whenever $v\in Y_i$, leaving the other coordinates free.
A set obtained by fixing any subset of the coordinates in this way is called a \emph{subcube}.
Since $Q_v$ has $r(v)$ fixed coordinates, it contains $2^{m-r(v)}$ points.

The biclique $B_i$ covers $uv$ if and only if $Q_u$ and $Q_v$ fix the $i$th coordinate at opposite values.
In particular, $Q_u$ and $Q_v$ are disjoint if $uv\in E(G)$.
Conversely, any two disjoint subcubes must fix some coordinate at opposite values.
Otherwise all their coordinate restrictions could be satisfied simultaneously, giving a point in their intersection.
See also~\cite{FishburnHammer1996,Pinto2014}.

In this setting, Alon's argument~\cite{Alon2026} assigns weight $1/\alpha_v$ to each vertex $v$.
These weights sum to at most one on any nonempty independent set $I$, since $\alpha_v\ge |I|$ for every $v\in I$.
We shall use this property with a different choice of weights.

\begin{lemma}\label{lem:count}
Let $B_1,B_2,\ldots,B_m$ be a biclique cover of $G$.
Assign a nonnegative weight $w(v)$ to each vertex $v$ of $G$ so that $\sum_{v\in I}w(v)\le 1$ for every independent set $I$ of $G$.
Then
\[
    \sum_{v\in V(G)}2^{-r(v)}w(v)\le 1.
\]
\end{lemma}

\begin{proof}
For each $x\in\{0,1\}^m$, the set of vertices $v$ for which $x\in Q_v$ is independent, so its total weight is at most one.
Summing over the $2^m$ points, we count the weight of each $v$ exactly $|Q_v|=2^{m-r(v)}$ times.
It follows that $\sum_{v\in V(G)}2^{m-r(v)}w(v)\le 2^m$.
Dividing by $2^m$ gives the desired inequality.
\end{proof}

\enlargethispage{.65\baselineskip}
Finally, for every integer $t$, we have
\begin{equation}\label{eq:integer}
    2^t\ge t+1,
\end{equation}
with equality if and only if $t=0$ or $1$.
For $t<0$ the right-hand side is nonpositive, and for $t\ge 2$ the expansion of $(1+1)^t$ contains positive terms besides $1+t$.

\section{Proof of Theorem~\ref{thm:chromatic}}\label{sec:first}

We proceed by induction on $k$.
Adding or deleting isolated vertices does not affect $b(G)$, since no biclique contains an isolated vertex of $G$.
For $k=2$, the graph $G$ contains an edge, so $b(G)\ge 2=b(K_2)$.
If $b(G)=2$, a cover attaining $b(G)$ consists of a single edge, and all the other vertices of $G$ are isolated.

Let $k\ge 3$, assume the result for chromatic number $k-1$, and put $h=\lceil\log k\rceil$.
Since $2^{h-1}<k\le 2^h$, we have $2^{h-1}\le k-1<2^h$.
If $k-1>2^{h-1}$, then $\lceil\log(k-1)\rceil=h$, so Theorem~\ref{thm:complete} gives $b(K_{k-1})=(h+1)(k-1)-2^h$.
If $k-1=2^{h-1}$, Theorem~\ref{thm:complete} gives $b(K_{k-1})=(h-1)(k-1)$, which again equals $(h+1)(k-1)-2^h$.
In either case,
\begin{equation}\label{eq:step}
    b(K_k)-b(K_{k-1})=h+1.
\end{equation}
Thus, to prove the lower bound by induction, it suffices to delete an independent set so that the chromatic number drops by one and the total order of a cover attaining $b(G)$ drops by at least $h+1$.
In a smallest counterexample, this deletion argument gives both an upper bound on the number of occurrences of the vertices of an independent set and a lower bound for each individual vertex.

\subsection{Deleting an independent set}\label{subsec:delete}

Suppose that the theorem fails for chromatic number $k$, and choose a counterexample $G$ of minimum order.
Then $b(G)\le b(K_k)$ and the nonisolated vertices of $G$ do not induce a copy of $K_k$.
Moreover, $G$ has no isolated vertex, since deleting one would give a smaller counterexample.

We first show that $\chi(G-v)=k-1$ for every $v\in V(G)$.
If $\chi(G-v)=k$, then $b(G-v)\ge b(K_k)$ by the minimality of $G$.
Since $v$ has positive degree, it occurs in at least one biclique of every cover.
Restricting a cover attaining $b(G)$ to $G-v$ gives $b(G-v)\le b(G)-1$, a contradiction.
Thus $\chi(G-v)\le k-1$, and equality follows since we may give $v$ a new color.

It follows that $G$ contains no $K_k$.
Indeed, since $G\ne K_k$, we could delete a vertex outside such a clique without decreasing the chromatic number.
Also, every vertex has degree at least $k-1$.
If $d_G(v)\le k-2$, some color in a proper $(k-1)$-coloring of $G-v$ would be missing from the neighborhood of $v$, and we could assign this color to $v$.

Fix a cover $B_1,B_2,\ldots,B_m$ of $G$ with $\sum_{i=1}^m |B_i|=b(G)$, and define $r(v)$ as in Section~\ref{sec:prelim}.

\begin{claim}\label{cl:independent}
For every nonempty independent set $I$ of $G$, we have $\sum_{v\in I}r(v)\le h$.
Moreover, if $G-I$ has no isolated vertices, then $b(G)-b(G-I)\le h$.
\end{claim}

\begin{proof}
Choose $v\in I$.
Since $G-I$ is a subgraph of $G-v$, we have $\chi(G-I)\le k-1$.
On the other hand, extending a proper coloring of $G-I$ by giving all of $I$ one new color shows that $k\le \chi(G-I)+1$.
Thus $\chi(G-I)=k-1$, and induction gives $b(G-I)\ge b(K_{k-1})$.

Let $c$ be the total order of the restricted cover of $G-I$.
The restriction removes at least $\sum_{v\in I}r(v)$ occurrences.
The resulting cover need not attain $b(G-I)$, so we use only $c\ge b(G-I)$.
Since $b(G)\le b(K_k)$, it follows from~\eqref{eq:step} that
\begin{equation}\label{eq:loss}
    \sum_{v\in I}r(v)\le b(G)-c
    \le b(G)-b(G-I)\le h+1.
\end{equation}
If $b(G)-b(G-I)<h+1$, both conclusions follow by integrality.

Suppose that $b(G)-b(G-I)=h+1$.
Both $b(G)\le b(K_k)$ and $b(G-I)\ge b(K_{k-1})$ must be equalities, since a strict inequality in either would give $b(G)-b(G-I)<h+1$ by~\eqref{eq:step}.
By the equality case of the induction hypothesis, the nonisolated vertices of $G-I$ induce a copy of $K_{k-1}$.
If $G-I$ had no isolated vertices, it would consist of this clique alone.
As $I$ is independent, all neighbors of $v$ would lie in the clique.
Since $d_G(v)\ge k-1$, the vertex $v$ would be adjacent to the entire clique, giving a $K_k$ in $G$, a contradiction.
This proves the second statement.

We may therefore choose an isolated vertex $u$ of $G-I$.
In every biclique containing $u$, the vertices in the part opposite to $u$ are neighbors of $u$ in $G$, so all of them belong to $I$.
Hence every such biclique is discarded in the restriction.
As $u\notin I$, we lose its $r(u)$ occurrences in addition to those of the vertices of $I$.
Since $r(u)\ge 1$,~\eqref{eq:loss} now yields
\[
    \sum_{v\in I}r(v)\le b(G)-c-r(u)\le h+1-r(u)\le h.
    \qedhere
\]
\end{proof}

\begin{claim}\label{cl:twice}
Each vertex of $G$ belongs to at least two bicliques in the cover.
\end{claim}

\begin{proof}
Every vertex has positive degree, so it belongs to at least one biclique.
Suppose that $v$ belongs only to $B_1=(X_1,Y_1)$, where $v\in X_1$.
Every edge incident with $v$ must be covered by $B_1$, so $Y_1$ is precisely the neighborhood of $v$.
If $u\in X_1\setminus\{v\}$, then $u$ is adjacent to every vertex of $Y_1$.
In a proper $(k-1)$-coloring of $G-v$, the color of $u$ would therefore be available for $v$, contradicting $\chi(G)=k$.

Thus $X_1=\{v\}$, and we may discard all of $B_1$ on deleting $v$.
Since $d_G(v)\ge k-1$, we have $b(G)-b(G-v)\ge |B_1|=1+d_G(v)\ge k$.
On the other hand, every vertex of $G-v$ has degree at least $k-2\ge 1$.
Claim~\ref{cl:independent} with $I=\{v\}$ therefore gives $b(G)-b(G-v)\le h$.
This is impossible, since $2^{k-1}\ge k$ by~\eqref{eq:integer} and hence $h=\lceil\log k\rceil\le k-1$.
\end{proof}

\subsection{Assigning weights to the vertices}\label{subsec:weights}

The next lemma shows how the bounds on $r(v)$ in Claims~\ref{cl:independent} and~\ref{cl:twice} allow us to apply Lemma~\ref{lem:count}.

\begin{lemma}\label{lem:weights}
Let $G$ be a graph with $\chi(G)=k\ge 2$, and let $h=\lceil\log k\rceil$.
Suppose that $B_1,B_2,\ldots,B_m$ is a biclique cover of $G$ in which each vertex occurs at least twice and $\sum_{v\in I}r(v)\le h$ for every independent set $I$ of $G$.
Then $\sum_{i=1}^m |B_i|\ge b(K_k)$, with strict inequality if $G\ne K_k$.
\end{lemma}

\begin{proof}
Fix a proper $k$-coloring of $G$, and let $S$ consist of the vertices that form color classes of size one.
Any two vertices of $S$ are adjacent, since otherwise we could combine their color classes and obtain a proper $(k-1)$-coloring.
Thus every independent set contains at most one vertex of $S$.

By~\eqref{eq:count} and Theorem~\ref{thm:complete}, our aim is to show that $\sum_{v\in V(G)}r(v)+2^h\ge k(h+1)$.
For any weights satisfying the hypothesis of Lemma~\ref{lem:count}, we may multiply the inequality in that lemma by $2^h$ and add $\sum_{v\in V(G)}r(v)$ to both sides.
This gives
\begin{equation}\label{eq:weighted}
    \sum_{v\in V(G)}r(v)+2^h
    \ge \sum_{v\in V(G)}\bigl(r(v)+2^{h-r(v)}w(v)\bigr).
\end{equation}
We shall choose the weights so that each color class contributes at least $h+1$ to the sum on the right, with strict inequality for every class of size at least two.

For $v\in S$, we choose $w(v)$ so that $r(v)+2^{h-r(v)}w(v)=h+1$.
For $v\notin S$, it suffices to make this expression greater than $(h+1)/2$, since the class containing $v$ has at least two vertices.
For these vertices, consider a common weight of the form $2^{-j}$, where $j$ is an integer.
By~\eqref{eq:integer} with $t=h-j-r(v)$, we have
$r(v)+2^{h-r(v)}2^{-j}=r(v)+2^{h-j-r(v)}\ge h-j+1$.
To keep the weight small while guaranteeing the required contribution, we take the largest integer $j$ for which $h-j+1>(h+1)/2$.
Equivalently, $j<(h+1)/2$, so the largest choice is $s=\lfloor h/2\rfloor$.
We therefore set
\[
    w(v)=
    \begin{cases}
        (h+1-r(v))\,2^{r(v)-h}, & v\in S,\\
        2^{-s}, & v\notin S.
    \end{cases}
\]

It remains to check that the weights sum to at most one on every independent set $I$.
Applying the hypotheses to individual vertices gives $2\le r(v)\le h$, so all weights are positive.
For $v\in S$, we have $w(v)=(t+1)/2^t\le 1$ by~\eqref{eq:integer}, where $t=h-r(v)$.
For $v\notin S$, we also have $w(v)=2^{-s}\le 1$.
This settles the case $|I|\le 1$.

Suppose that $|I|\ge 2$.
Since $2|I|\le\sum_{v\in I}r(v)\le h$, we have $2\le |I|\le s$.
If $I$ meets $S$, let $u$ be the unique vertex of $I\cap S$.
Otherwise, choose any $u\in I$.
In either case, all vertices of $I\setminus\{u\}$ have weight $2^{-s}$.

We claim that $w(u)\le 3/4$.
If $u\notin S$, then $w(u)=2^{-s}\le 1/4$.
If $u\in S$, another vertex of $I$ occurs at least twice, so $r(u)\le h-2$.
Putting $t=h-r(u)\ge 2$, we obtain $w(u)=(t+1)/2^t\le 3/4$, since this expression equals $3/4$ at $t=2$ and decreases thereafter.
Indeed, $t+2<2(t+1)$ for $t\ge 2$.
It follows that
\[
    \sum_{v\in I}w(v)=w(u)+\frac{|I|-1}{2^s}
    \le \frac34+\frac{s-1}{2^s}\le 1,
\]
where the last inequality follows from~\eqref{eq:integer} with $t=s-2$.

We may now apply~\eqref{eq:weighted}.
Each singleton color class contributes $h+1$ to the right-hand side.
Every other class contributes at least $2(h-s+1)>h+1$.
Summing over the $k$ classes and using~\eqref{eq:count} gives $\sum_{i=1}^m|B_i|\ge k(h+1)-2^h=b(K_k)$.
If equality holds, every color class is a singleton, so $V(G)=S$.
Since the vertices of $S$ are pairwise adjacent, we have $G=K_k$.
\end{proof}

By Claims~\ref{cl:independent} and~\ref{cl:twice}, the cover chosen in Subsection~\ref{subsec:delete} satisfies the hypotheses of Lemma~\ref{lem:weights}.
Since $G$ contains no $K_k$, the strict inequality in the lemma gives $b(G)=\sum_{i=1}^m |B_i|>b(K_k)$.
This contradiction completes the proof of Theorem~\ref{thm:chromatic}.
\hfill$\square$

\subsection{Bipartite coverings}

Alon~\cite{Alon2026} considered coverings by bipartite graphs on subsets of $V(G)$, allowing the covering graphs to contain edges outside $G$.
The sum of their orders is called the \emph{capacity} of the covering.
Theorem~\ref{thm:chromatic} also gives the minimum capacity among graphs of chromatic number $k$.

\begin{corollary}\label{cor:capacity}
Let $G$ be a graph with $\chi(G)=k\ge 2$.
If a collection of bipartite graphs on subsets of $V(G)$ covers every edge of $G$, then the sum of their orders is at least $b(K_k)$.
Equality is attainable if and only if the nonisolated vertices of $G$ induce a copy of $K_k$.
\end{corollary}

\begin{proof}
Discard all edgeless members of the covering.
For each remaining graph, we choose a bipartition and add all missing edges between its two parts.
Let $H$ be the graph on $V(G)$ whose edge set is the union of the edge sets of the resulting bicliques.
Let $c$ denote the sum of the orders of the original bipartite graphs.
Completing each bipartite graph adds no vertices, so the resulting bicliques cover $H$ with total order at most $c$.
Moreover, $\chi(H)\ge k$, since every edge of $G$ is present in $H$.
By Theorem~\ref{thm:chromatic} and~\eqref{eq:step}, we get
\[
    c\ge b(H)\ge b(K_{\chi(H)})\ge b(K_k).
\]

If $c=b(K_k)$, all three inequalities are equalities.
As $b(K_n)$ is strictly increasing for $n\ge 2$ by~\eqref{eq:step}, we have $\chi(H)=k$.
Theorem~\ref{thm:chromatic} now implies that the nonisolated vertices of $H$ induce a copy of $K_k$.
If an edge of this clique were missing from $G$, we could assign the same color to its ends and distinct colors to the other $k-2$ vertices of the clique.
All remaining vertices are isolated in $G$, so this would give a proper $(k-1)$-coloring of $G$.
Hence $G=H$.
Conversely, if deleting the isolated vertices of $G$ leaves a copy of $K_k$, any biclique cover of this copy attaining $b(K_k)$ gives the desired covering.
\end{proof}

\section{Proof of Theorem~\ref{thm:number}}\label{sec:second}

A cover of $K_k$ by $m$ bicliques gives $k$ pairwise disjoint subcubes of $\{0,1\}^m$, one for each vertex of $K_k$.
We first show that if the cover attains $b(K_k)$, these subcubes fill the entire cube.
We can then bound $m$ by relating the number of coordinates to the number of subcubes in the partition.

\subsection{The number of occurrences of each vertex}

Let $k\ge 2$ and $h=\lceil\log k\rceil$.
For a cover of $K_k$ by bicliques $B_i=(X_i,Y_i)$, $1\le i\le m$, define $r(v)$ and $Q_v$ as in Section~\ref{sec:prelim}.

\begin{lemma}\label{lem:profile}
Let $B_1,B_2,\ldots,B_m$ be a biclique cover of $K_k$.
Then $\sum_{i=1}^m |B_i|=b(K_k)$ if and only if exactly $2^h-k$ vertices occur in $h-1$ bicliques each and every other vertex occurs in $h$ bicliques.
In this case the subcubes $Q_v$, $v\in V(K_k)$, form a partition of $\{0,1\}^m$.
\end{lemma}

\begin{proof}
Suppose that $\sum_{i=1}^m|B_i|=b(K_k)$.
Any two distinct vertices of $K_k$ lie in opposite parts of some biclique, so their subcubes are disjoint.
Hence $\sum_v|Q_v|\le 2^m$.
Substituting $|Q_v|=2^{m-r(v)}$ and multiplying by $2^{h-m}$ gives the first inequality below.
For the second, we apply~\eqref{eq:integer} with $t=h-r(v)$ to each vertex.
Thus
\[
    2^h\ge \sum_{v\in V(K_k)}2^{h-r(v)}
    \ge \sum_{v\in V(K_k)}\bigl(h+1-r(v)\bigr)
    =k(h+1)-b(K_k)=2^h,
\]
where the last two equalities follow from~\eqref{eq:count} and Theorem~\ref{thm:complete}, respectively.

Since the two ends of the chain are equal, both inequalities are equalities.
The first gives $\sum_v|Q_v|=2^m$, so the pairwise disjoint subcubes form a partition.
In the second inequality, equality must hold for each vertex, since a strict inequality in even one summand would make the sum strictly larger.
The equality condition in~\eqref{eq:integer} now gives $r(v)\in\{h-1,h\}$ for every $v$.

Each vertex with $r(v)=h-1$ contributes $2$ to the first sum, and each vertex with $r(v)=h$ contributes $1$.
If there are $a$ vertices of the first kind, then $2a+(k-a)=2^h$, whence $a=2^h-k$.
Conversely, if the numbers of occurrences are as stated, then~\eqref{eq:count} gives $\sum_{i=1}^m|B_i|=kh-(2^h-k)=b(K_k)$.
\end{proof}

\subsection{Bounds on the number of bicliques}

A partition of $\{0,1\}^m$ into subcubes is said to be \emph{tight} if each coordinate is fixed in at least one member of the partition.
A partition is a minimal cover of the cube, since deleting any member would leave its points uncovered.
We shall use the following special case of Tarsi's lemma.

\begin{lemma}[Tarsi, see \cite{AharoniLinial1986,FilmusEtAl2023}] \label{lem:tarsi}
Every tight partition of $\{0,1\}^m$ into subcubes has at least $m+1$ members.
\end{lemma}

For the case of equality we use a result of Kullmann, which we state in terms of subcubes.
Recall that a \emph{full binary tree} is a rooted tree in which every internal vertex has exactly two children.

\begin{lemma}[Kullmann~\cite{Kullmann2011}]\label{lem:tree}
Suppose that a tight partition of $\{0,1\}^m$ consists of $m+1$ subcubes.
Then the subcubes are in one-to-one correspondence with the leaves of a full binary tree.
The internal vertices are labeled with the $m$ coordinates, each used exactly once, and the two edges from each internal vertex to its children are labeled $0$ and $1$.
To obtain the subcube of a leaf, follow the path from the root to that leaf.
Whenever the path leaves an internal vertex labeled $i$ along an edge labeled $a$, fix $x_i=a$.
All other coordinates are free.
\end{lemma}

To see the correspondence with Kullmann's formulation, consider a subcube specified by $x_i=a_i$ for $i$ in a set $J$ of coordinates.
Associate with this subcube the clause asserting that at least one of these equalities fails.
The clause is false precisely on that subcube.
Thus each point of the cube makes exactly one clause false, and no point satisfies all the clauses.
Any two clauses contain opposite conditions on some variable, since their subcubes are disjoint.
By tightness all $m$ variables occur, and there are $m+1$ clauses.
In Kullmann's terminology, this is an unsatisfiable hitting clause-set of deficiency one.
In the tree representation of such a clause-set, a leaf clause is false exactly when the variables along its path take the values on the corresponding edges.
These points form exactly the subcube described in Lemma~\ref{lem:tree}.

We now suppose that $\sum_{i=1}^m|B_i|=b(K_k)$.
By Lemma~\ref{lem:profile}, the $k$ subcubes $Q_v$ partition $\{0,1\}^m$.
Since each subcube is nonempty, $k\le 2^m$, giving $m\ge h$.
For each $i$, the vertices of $X_i$ and $Y_i$ give subcubes fixing $x_i$ at $0$ and $1$, respectively.
Both parts are nonempty, so the partition is tight.
Lemma~\ref{lem:tarsi} gives $k\ge m+1$, or equivalently $m\le k-1$.

If $m=k-1$, then the partition has $m+1$ members, and we may apply Lemma~\ref{lem:tree}.
For distinct vertices $u$ and $v$ of $K_k$, consider the two paths from the root to the leaves corresponding to $Q_u$ and $Q_v$.
The paths agree until they reach their last common vertex.
There they take different edges, so the two subcubes fix the coordinate of this vertex at opposite values.
Before this vertex the fixed values agree, and after it the two paths use disjoint sets of coordinates, since no coordinate labels two internal vertices.
Thus the subcubes fix opposite values at exactly one coordinate.
By Section~\ref{sec:prelim}, the covering multiplicity of $uv$ is one.
Conversely, if each edge is covered exactly once, the edge sets of the bicliques partition $E(K_k)$, so Theorem~\ref{thm:gp} gives $m\ge k-1$.
Together with the upper bound for covers attaining $b(K_k)$, this gives $m=k-1$.

\subsection{Constructing the covers}\label{subsec:construct}

It remains to construct a cover attaining $b(K_k)$ for each integer $m$ with $h\le m\le k-1$.
We first construct one with $k-1$ bicliques.

The depth of a vertex in a rooted tree is its distance from the root.
Start with a full binary tree having $2^{h-1}$ leaves, all at depth $h-1$.
For $k=2$, this tree consists of the root alone.
Choose $k-2^{h-1}$ leaves and give each of them two children.
This is possible since $1\le k-2^{h-1}\le 2^{h-1}$.
Each such operation increases the number of leaves by one, so the resulting tree has $k$ leaves.
Exactly $2^{h-1}-(k-2^{h-1})=2^h-k$ leaves remain at depth $h-1$, and all the others are at depth $h$.

Identify the leaves with the vertices of $K_k$.
For each internal vertex, form the biclique whose parts are the sets of leaves in its left and right subtrees.
Given two leaves, let $z$ be their lowest common ancestor, that is, the last common vertex of their paths from the root.
The two leaves lie in opposite parts of the biclique at $z$.
At each proper ancestor of $z$ they lie in the same child subtree, and no other internal vertex has both leaves as descendants.
Thus every edge is covered exactly once.
Furthermore, each leaf occurs in precisely the bicliques corresponding to its ancestors, so its number of occurrences is its depth.
By Lemma~\ref{lem:profile}, the sum of the orders is $b(K_k)$.

A full binary tree with $k$ leaves has $k-1$ internal vertices.
Indeed, the tree consisting of the root alone has one leaf and no internal vertices, and giving a leaf two children increases each count by one.
As at least one leaf of the original tree was given two children, the new tree has a path from the root to a leaf of depth $h$.
Thus the internal vertices occur at exactly the $h$ depths $0,1,\ldots,h-1$.

At each depth, the corresponding bicliques have pairwise disjoint vertex sets, since the subtrees rooted at distinct vertices of the same depth are disjoint.
We may replace two bicliques $B_i=(X_i,Y_i)$ and $B_j=(X_j,Y_j)$ at that depth by $(X_i\cup X_j,Y_i\cup Y_j)$.
The two new parts are disjoint, and every edge between them belongs to $K_k$.
The new biclique contains all edges of $B_i$ and $B_j$ and has order $|B_i|+|B_j|$. We assign it the same depth as $B_i$ and $B_j$.
Its vertex set remains disjoint from those of all other bicliques at that depth.
The edges between $X_i$ and $Y_j$ and between $X_j$ and $Y_i$ are now covered at least twice, since each was already covered by a biclique other than $B_i$ and $B_j$.

Repeat this operation until only one biclique remains at each depth.
Each step reduces the number of bicliques by one and preserves the sum of their orders.
Thus we obtain every number of bicliques from $k-1$ down to $h$, including both endpoints.
This completes the proof of Theorem~\ref{thm:number}.
\hfill$\square$

For example, the tree in Figure~\ref{fig:tree} gives the cover of $K_6$ by five bicliques described in the introduction.
The root $p$ gives $B_1$ in Figure~\ref{fig:cover}.
Combining the bicliques at $u$ and $v$ gives $B_3$, and then combining those at $s$ and $t$ gives $B_2$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
    x=1cm,y=.95cm,
    inner/.style={circle,draw=edgeblue,fill=edgeblue!6,minimum size=5.8mm,inner sep=.5pt},
    leaf/.style={circle,fill=edgeblue,inner sep=1.8pt},
    bit/.style={font=\footnotesize,fill=white,inner sep=1.6pt},
    every label/.style={font=\small,inner sep=2.3pt}]
  \node[inner] (p) at (0,0) {$p$};
  \node[inner] (s) at (-3.4,-1.12) {$s$};
  \node[inner] (t) at (2.15,-1.12) {$t$};
  \node[inner] (u) at (.6,-2.24) {$u$};
  \node[inner] (v) at (3.7,-2.24) {$v$};
  \foreach \z/\x in {a/-4.65,b/-2.15}
    \node[leaf,label=below:$\z$] (\z) at (\x,-2.24) {};
  \foreach \z/\x in {c/-.2,d/1.4,e/2.9,f/4.5}
    \node[leaf,label=below:$\z$] (\z) at (\x,-3.36) {};
  \foreach \z/\l/\r in {p/s/t,s/a/b,t/u/v,u/c/d,v/e/f}{
    \draw[edgeblue,line width=.65pt] (\z)--node[bit] {$0$} (\l);
    \draw[edgeblue,line width=.65pt] (\z)--node[bit] {$1$} (\r);
  }
\end{tikzpicture}
\caption{A binary tree giving a partition of the edges of $K_6$ into five bicliques.}
\label{fig:tree}
\end{figure}

\subsection{Covers with the fewest bicliques}\label{subsec:matching}

We conclude by describing all covers of $K_k$ by $h$ bicliques whose orders sum to $b(K_k)$.
Regard $\{0,1\}^h$ as a graph in which two points are adjacent if they differ in exactly one coordinate.
By Lemma~\ref{lem:profile}, the $Q_v$ form a partition, and exactly $2^h-k$ of them have one free coordinate each.
Each of these subcubes is an edge, and every other subcube is a single point.
Since the subcubes are pairwise disjoint, the edges form a matching and the single points are precisely the unmatched vertices.

Conversely, choose any matching of $2^h-k$ edges of the cube.
Such a matching exists, since the edges parallel to one coordinate form a matching of size $2^{h-1}$ and $0\le 2^h-k<2^{h-1}$.
For $k=2^h$, take the empty matching.
The matching leaves $2^h-2(2^h-k)=2k-2^h$ points unmatched.
Its edges and the unmatched points therefore partition the cube into $(2^h-k)+(2k-2^h)=k$ subcubes.
Identify these subcubes with the vertices of $K_k$.

For each coordinate $i$, put the vertices whose subcubes fix $x_i=0$ in one part of $B_i$ and those whose subcubes fix $x_i=1$ in the other.
A vertex whose subcube leaves $x_i$ free does not belong to $B_i$.

To verify that both parts of $B_i$ are nonempty, choose an unmatched point $x$, which exists since $2k-2^h>0$.
Change only the $i$th coordinate of $x$ to obtain $y$.
The subcube containing $y$ must fix this coordinate, since otherwise it would also contain $x$, which already forms a subcube by itself.
Thus the subcubes containing $x$ and $y$ give vertices in opposite parts of $B_i$.

Any two of the $k$ subcubes are disjoint, so they fix some coordinate at opposite values.
It follows that the $h$ bicliques cover $K_k$.
A vertex corresponding to a matching edge occurs $h-1$ times, and one corresponding to an unmatched point occurs $h$ times.
Lemma~\ref{lem:profile} therefore gives the required sum of the orders.

For the cover in Figure~\ref{fig:cover}, let the left and right parts of each biclique correspond to $0$ and $1$, respectively.
For instance, $a$ lies in the left parts of $B_1$ and $B_2$ and does not occur in $B_3$.
Hence the first two coordinates of $Q_a$ are fixed at $0$, and the third is free.
As shown in Figure~\ref{fig:cube}, the subcubes for $a$ and $b$ are the two edges $\{000,001\}$ and $\{010,011\}$ of the $3$-dimensional cube.
The four unmatched points $100$, $101$, $110$, and $111$ correspond to $c$, $d$, $e$, and $f$, respectively.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
    point/.style={circle,fill=edgeblue,inner sep=1.8pt},
    line/.style={draw=edgeblue!75,line width=.7pt},
    matched/.style={draw=edgeaccent,line width=1.55pt},
    every label/.style={font=\small,inner sep=3pt}]
  \foreach \i/\x in {0/0,1/6.1}{
    \begin{scope}[xshift=\x cm]
      \coordinate (A) at (-1.45,.77);
      \coordinate (B) at (1.45,.77);
      \coordinate (C) at (-1.45,-.77);
      \coordinate (D) at (1.45,-.77);
      \draw[line] (A)--(B)--(D)--(C)--cycle;
      \ifnum\i=0
        \draw[matched] (A)--node[above,text=black] {$a$} (B);
        \draw[matched] (C)--node[below,text=black] {$b$} (D);
        \foreach \p/\pos/\code in {A/left/000,B/right/001,C/left/010,D/right/011}
          \node[point,label=\pos:$\code$] at (\p) {};
      \else
        \foreach \p/\pos/\code/\letter/\side in {A/left/100/c/above,B/right/101/d/above,C/left/110/e/below,D/right/111/f/below}
          \node[point,label=\pos:$\code$,label=\side:$\letter$] at (\p) {};
      \fi
      \node[font=\small] at (0,0) {$x_1=\i$};
    \end{scope}
  }
\end{tikzpicture}
\caption{The matching corresponding to Figure~\ref{fig:cover} consists of the two bold edges labeled $a$ and $b$. The edges joining the two faces of the cube are omitted.}
\label{fig:cube}
\end{figure}

\section*{Acknowledgement}

\noindent This research is supported by the National Key R\&D Program of China under grant number 2024YFA1013900 and the NSFC under grant number 12471327.

\section*{Declaration}

\noindent\textbf{Conflict of interest.}
The authors declare that they have no known competing financial interests or personal relationships that could have appeared to influence the work reported in this paper.

\medskip
\noindent\textbf{Data availability.}
No data were used for the research described in this article.

\section*{Declaration of AI use}

With the assistance of ChatGPT, the authors found a suitable weight $2^{-\lfloor h/2\rfloor}$ for vertices in nonsingleton color classes.
With this choice, each such class contributes more than $h+1$ to the right-hand side of~\eqref{eq:weighted}, and every independent set has total weight at most one.
\pdfbookmark[1]{References}{references}

\end{document}